\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,enumitem,tikz,fancyhdr}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,pdftitle={Strip packing with arbitrary rotations I. Lower bounds, angle restrictions and fractional packings}]{hyperref}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{RGB}{17,48,70}
\definecolor{sea}{RGB}{0,112,112}
\definecolor{rust}{RGB}{176,78,33}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}

\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\eps}{\varepsilon}

\newcommand{\para}[1]{\par\medskip\noindent\textbf{\color{ink}#1.}\enspace}

\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\setlist[itemize]{label=$\bullet$}
\allowdisplaybreaks

\newcommand{\runningtitle}[1]{\fancyhead[L]{\small\color{ink}#1}}
\hypersetup{bookmarksnumbered=true,pdfsubject={Approximation algorithms for strip packing of rectangles at exact width}}
\begin{document}
\thispagestyle{plain}
{\noindent\color{sea}\sffamily\small RESEARCH MANUSCRIPT I \hfill 2 JANUARY 2027\par}
\vspace{6mm}
{\noindent\LARGE\bfseries\color{ink}Strip packing with arbitrary rotations\par}
\vspace{2mm}
{\noindent\large Lower bounds, angle restrictions and fractional packings\par}
{\noindent\large Klaus Jansen, University of Kiel}

\vspace{3mm}
\noindent\rule{\textwidth}{.5pt}
\begin{abstract}
A finite choice of directions can double the optimum strip height asymptotically, even for identical rectangles with largest short side negligible compared with the optimum. For rectangles longer than the strip width we give an obstruction to any additive guarantee expressed solely in terms of the short sides. Our third result embeds bin packing in arbitrarily flat instances, preserving the integral and fractional optima up to a common scale. Applied to the two bin-packing results of Jansen, Ohnesorge and Pirotton, it gives explicit gap and hardness bounds even with distinct lengths and an exact area lower bound for the fractional optimum.
\end{abstract}

\section{Introduction}\label{intro}
A strip of width $W>0$ has a fixed floor and no upper boundary. We must pack $n\ge1$ closed rectangles of side lengths $a_i\ge b_i>0$ in $[0,W]\times[0,Y]$ for the least possible height $Y$. Rectangles may touch along their boundaries provided their interiors are disjoint. Each rectangle can be translated and rotated independently by any real angle. We write
\[
  H=\OPT,\qquad A=\sum_i a_i b_i,\qquad B=\max_i b_i,\qquad D=\max_i a_i,
  \qquad Z=\sqrt{\max\{0,D^2-W^2\}} .
\]
The two maxima may come from different items. A disk of diameter $b_i$ fits inside rectangle $i$, so $B\le W$ is necessary. It is sufficient because all long sides can be placed vertically in a stack. On feasible instances,
\[
           \max\{B,A/W,Z\}\le H\le nD .
\]
The bound $Z$ follows by projecting an edge of length $D$ onto the axes. Compactness gives a minimum since centers and unit directions in the stack's bounding box form a bounded set and feasibility is closed. When $D\le W$, a horizontal stack improves the upper bound to $nB$.

\para{Why the additive scale matters}
A bound of the form $(1+\eps)H+g(1/\eps)B$ can be informative for very thin rectangles even when an additive multiple of $W$ would dominate $H$. There are three obstacles to understanding the best possible error. The available angles change the benchmark, a side longer than $W$ forces a positive rise, and a collection of very thin items can still encode an integral partition problem. We study these obstacles separately.

\subsection{Results and computational model}
Lengths are positive binary rationals. Let $L$ be their total encoding length including the item list and $W$, with $n\le L$. All time bounds count bit operations. Accuracy is an integer $t\ge1$, with $\eps=1/t$. Given any rational $0<\eps\le1$, we can read it, compute $t=\lceil1/\eps\rceil$, and use $1/t\le\eps$. We charge the additional cost of reading and converting this parameter. An output placement gives a rational center and a rational unit vector along the long edge of each rectangle. The perpendicular vector is then rational too. The optimum permits real data throughout.

For a fixed finite set $\mathcal S$ containing the horizontal direction, write $H_{\mathcal S}$ for the optimum restricted to these directions, measured modulo $\pi$. Write $H_{90}$ for the choice of horizontal and vertical long sides. In Section~\ref{angles} we prove $H_{\mathcal S}\le 2H+B$ for $D\le W$ and show that the coefficient two is attained in the limit even as $H/B\to\infty$ and $H/W\to0$. Corollary~\ref{anglecount} also bounds the necessary size of lists chosen before the input dimensions are seen.

The second result concerns $D>W$. Here the coefficient of $Z$ is required to be the same for all accuracies. Throughout, an algorithm with a height guarantee must produce a feasible packing.
\begin{theorem}[Necessary extra height]\label{necessary}
Fix a rational ratio $D/W>1$. Suppose a packing of height at most $(1+1/t)H+\lambda Z+f(t)B$ can be computed in polynomial time for every fixed $t$, with finite $f(t)$ and a coefficient $\lambda$ independent of $t$. Unless $\mathrm P=\mathrm{NP}$,
\[
                   \lambda\ge\max\{1/2,\ Z/(2D-Z)\}.
\]
Thus a single coefficient valid for all ratios must be at least one.
\end{theorem}

The last conclusion follows along $D/W\to\infty$. The bound at a fixed ratio need not equal one. Section~\ref{optimize} proves a stronger implicit bound, exceeding $0.801$ on $Z$ when $D=2W$. The obstruction already holds when all long sides are equal and $B/W$ tends to zero. Consequently $B$ alone cannot be the additive scale at any such ratio.

\para{Lower bounds on the short-side error}
For $D\le W$ our geometric reduction preserves both the optimum bin count and the physical-item configuration LP after multiplication by $B$. Here the strip LP may use arbitrary subsets at arbitrary angles. Here $g(t)$ is the coefficient in a deterministic guarantee $(1+1/t)H+g(t)B$ with time polynomial in $L,t$. Write $\Phi(x)=\sqrt{\ln x/\ln\ln x}$ for sufficiently large $x$. Applying the two bin-packing results reported by Jansen, Ohnesorge and Pirotton~\cite[Theorems 1 and 2]{jop} gives, respectively,
\[
  H-\operatorname{LP}_{\rm strip}\ge(1/2-o(1))B\Phi(n),
  \qquad
  \limsup_{t\to\infty}\frac{g(t)}{\Phi(t)}\ge\frac{1}{174}
       \quad\text{unless }\mathrm P=\mathrm{NP}.
\]
The first bound holds with pairwise distinct lengths. For the second bound with distinct lengths the constant is $1/2625$. In each case the short sides are identical and the LP attains the area lower bound. Section~\ref{hard} isolates the precise preprint assumptions. All geometric reductions are proved independently of them.

\subsection{Context and proof ideas}
For prescribed orientations Kenyon and R\'emila~\cite{kr} gave an asymptotic fully polynomial scheme. Jansen and van Stee~\cite{jv} considered quarter turns. Jansen and Solis-Oba~\cite{js} obtained a unit additive term in the unit-width setting with bounded sides for both variants. Jansen and Pirotton~\cite[Theorems 1 and 2]{jp} give an absolute $(3/2+\eps)$ bound for the discrete models, with a running time of $2^{t^{O(1)}}L^{O(1)}$. The approximation in each case compares with the optimum for the allowed orientations. A lower bound against that optimum need not survive the introduction of new angles. The embedding in Section~\ref{hard} proves that the $3/2$ obstruction does survive.

Continuous rotations occur in optimization models for irregular strip packing~\cite{ccs,pao}. Abrahamsen, Miltzow and Seiferth~\cite{ams} study the complexity of exact packing for more general shapes. Our reductions use only rectangles. For the lower bound on $Z$ we consider moving horizontal sections. Their order cannot change while they are all present. A section moving far sideways forces unused area. For the embedding we look instead at vertical sections and use rational denominators to recover exact bin capacities from slightly shortened intervals.

The next section constructs the angle examples. Section~\ref{longlower} proves Theorem~\ref{necessary} by a partition reduction. Section~\ref{hard} treats both the integral reduction and the fractional relaxation.

\section{How much can a small rotation save?}\label{angles}
The following comparison uses only the geometry of the rectangles. It explains why rounding all angles to a fixed grid could destroy the guarantee even on identical items. Represent an orientation by the direction of the long side modulo $\pi$. For a set $\mathcal S$ of allowed orientations, let $H_{\mathcal S}$ be the least attainable height, or $+\infty$ if none is feasible.

\begin{theorem}[Tight asymptotic loss for a fixed choice of angles]\label{factor2}
Let $\mathcal S$ be any fixed finite set containing the horizontal direction. On $D\le W$,
\[
                     H_{\mathcal S}\le 2H+B .
\]
There are rational instances of identical rectangles with $D\le W$, $H/W\to0$, $H/B\to\infty$ and $H_{\mathcal S}/H\to2$. In particular this holds for $H_{90}$.
\end{theorem}

\begin{proof}
\textbf{Upper bound.}
Normalize $W=1$ and put every long side horizontally. We use the shelf argument of Coffman et al.~\cite{cgjt}. Stack items of width above $1/2$ individually. Each contributes height at most twice its area. Sort the rest by decreasing height and fill one shelf at a time. Every closed shelf uses width at least $1/2$ and has all its items at least as high as the first item of the next shelf. Thus twice the shelf area pays for the next shelf height. Adding the first height at most $B$ gives $2A+B\le2H+B$.

\smallskip\noindent
\textbf{Construction.}
Take an integer $r\ge10$, set $m=r^2$ and choose a positive rational $p<1$ so small that
\[
   z=\frac{2p}{1+p^2}<\frac1{4r},\qquad c=\frac{1-p^2}{1+p^2}.
\]
Thus $c^2+z^2=1$. Take $2m$ rectangles with
\[
                 a=\frac12+\frac{z^2}{10},\qquad b=\frac zr .
\]
Place $m$ in each of two columns. For $0\le j<m$, the lower corner in local column coordinates is $(bz,jb/c)$. The edge vectors are $a(c,z)$ and $b(-z,c)$. Projecting onto $(-z,c)$ gives successive intervals of length $b$ with disjoint interiors, since the base points differ by $(0,b/c)$. All horizontal coordinates lie between zero and
\[
    ac+bz\le\left(\frac12+\frac{z^2}{10}\right)(1-z^2/2)+\frac{z^2}{r}
      <\frac12 .
\]
All vertical coordinates lie between zero and $az+mb/c$, since $bc\le b/c$. Consequently
\begin{equation}\label{sandwich}
       rz<2raz=A\le H\le az+\frac{rz}{c},\qquad H/B>r^2 .
\end{equation}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
\draw[ink,semithick] (0,3.55)--(0,0)--(6,0)--(6,3.55);
\draw[ink!40,dashed] (3,0)--(3,3.55);
\foreach \x in {0,3}{
\foreach \i in {0,...,7}{
\begin{scope}[shift={(\x+.12,.37*\i+.04)}]
\filldraw[sea,fill=sea!16,thin] (0,0)--(2.82,.48)--(2.759,.84)--(-.061,.36)--cycle;
\end{scope}}}
\node[ink,font=\small] at (3,-.43){Two tilted stacks};
\end{scope}
\begin{scope}[xshift=7.65cm]
\draw[ink,semithick] (0,3.55)--(0,0)--(6,0)--(6,3.55);
\foreach \i in {0,...,7}{
\filldraw[rust,fill=rust!12] ({2.6*mod(\i,2)},.405*\i+.02) rectangle ++(3.4,.405);}
\draw[ink,thick,dashed] (3,-.05)--(3,3.55);
\node[ink,font=\small] at (3,-.43){Horizontal copies cross the middle};
\end{scope}
\end{tikzpicture}
\end{center}
\noindent{\small Schematic with exaggerated tilt and thickness. The right panel shows only the first eight horizontal copies. Each horizontal copy occupies its own height interval.\par}

\medskip\noindent
\textbf{Restriction on directions.}
Horizontal copies have width $a>1/2$, so they require exactly $2mb=2rz$ in total height. Every nonhorizontal direction in $\mathcal S$ has a positive absolute sine. If such directions exist, write $\sigma_0$ for the least of these sines. A rectangle with such a direction needs height at least $a\sigma_0$. Choose $p$ so that $2rz<a\sigma_0$ as well. Then $H_{\mathcal S}=2rz$. Taking $r\to\infty$ and, for example, $p=r^{-3}$ for all sufficiently large $r$, we have $rz\to0$ and $c\to1$. By \eqref{sandwich},
\[
              \frac{2}{a/r+1/c}\le\frac{H_{\mathcal S}}{H}<2 .
\]
The lower bound tends to two. This proves all the limits.
\end{proof}

\para{How many directions must be made available?}
The example gives a bit-complexity restriction even when the allowed directions can depend on an upper bound on the input length. The following statement concerns a shared list, chosen before seeing the dimensions.

\begin{cor}[Lists chosen in advance]\label{anglecount}
Fix $1\le\rho<2$ and $K\ge0$. There is a fixed item count $n_0$ such that any list of directions supporting height $\rho H+KB$ on \emph{every} unit-width instance of $n_0$ items with $D\le1$ and encoding length at most $L$ must contain $\Omega_{\rho,K}(L)$ distinct absolute sines. A uniform angular grid starting at zero, with step $\pi/N$ modulo $\pi$, must have $N=2^{\Omega_{\rho,K}(L)}$.
\end{cor}
\begin{proof}
Fix $r$ sufficiently large that $\rho(1+1/r)+K/r^2<2$ and $r\ge10$. Set $n_0=2r^2$. Use the construction above with $p=2^{-k}$. For all sufficiently large $k$, \eqref{sandwich} gives
\[
             \rho H+KB\le rz\left(\rho(a/r+1/c)+K/r^2\right)<2rz .
\]
Let $\sigma$ be the absolute sine of a used direction. Its long edge gives $a\sigma<2rz$, hence $\sigma<4rz$. If every $\sigma\le z/4$, the horizontal interval on which the vertical section joins the two long sides has length
\[
      a\sqrt{1-\sigma^2}-b\sigma
      \ge \tfrac12+z^2(1/10-1/16-1/(4r))>\tfrac12 .
\]
Indeed $\sqrt{1-\sigma^2}\ge1-\sigma^2$, $a<1$, and $b=z/r$. Every such interval contains $1/2$ in its interior. On that line each section has length at least $b$, forcing height at least $2mb=2rz$, a contradiction. Thus some sine lies in $(z/4,4rz)$.

Now $2^{-k}\le z\le2^{1-k}$. Taking exponents in steps of a fixed integer $d$ with $2^d>32r$ makes the required intervals disjoint. The encoding length is at most $C_r(k+1)$ for a constant $C_r$, so $\Omega_r(L)$ such exponents fit. For the largest one a nonzero sine $2^{-\Omega_r(L)}$ or smaller is needed. On the uniform grid with $N\ge2$ the smallest nonzero sine is $\sin(\pi/N)\ge2/N$, proving the second assertion.
\end{proof}

A direction list built from the actual item dimensions is unrestricted by this corollary. In particular a list based on normalized slopes may use a trial height to represent exponentially small physical angles with polynomial bit length.

\section{The coefficient on the extra length}\label{longlower}
We prove Theorem~\ref{necessary} by reduction from \textsc{Partition}. No additive bin-packing hardness assumption is needed. Fix a rational $D/W>1$ and put $w=W/D$ and $z=Z/D=\sqrt{1-w^2}$. The construction forces height at least $2+\tau(z)-o(1)$ in the \textsc{no} case after scaling $D$ to one, whereas height two suffices in the \textsc{yes} case. Here $\tau(z)$ will be obtained by minimizing two explicit geometric bounds in Section~\ref{optimize}.

\para{Two horizontal lines and a partition}

Normalize $D=1$ throughout the lower-bound proof and write $w=W/D<1$. Every rectangle is $1$ by $b_i$ with $b_i\le q=\max b_i$. Thus $z=\sqrt{1-w^2}$. We consider lists with $\sum_i b_i=2w$, of total area $2w$. Any packing has height at least two. Call a list a \textsc{yes} instance if it can be partitioned into two sublists with sum $w$ each. The other lists are \textsc{no} instances.

\para{Full horizontal sections}
Write $(s_i,c_i)$ for the upward unit direction of the long side, so $c_i>0$, $|s_i|\le w$, $c_i\ge z$. The vertical interval between the upper endpoint of the lower short edge and the lower endpoint of the upper short edge is called the core. It has length
\[
 L_i=c_i-b_i|s_i|\ge z-q .
\]
On that closed interval the horizontal section joins the long sides. It has constant length $b_i/c_i\ge b_i$ and its midpoint moves at slope $s_i/c_i$ in the coordinate $x$ as a function of $y$. Each end outside the core has vertical extent at most $q$. All other horizontal sections have length at most $b_i/c_i$.

\begin{lemma}\label{stab}
If all cores have length at least $l>0$ and the packing height $T$ is less than $3l$, the list of $b_i$ can be partitioned into two lists of sum $w$ each.
\end{lemma}
\begin{proof}
The interior of every core contains $T/3$ or $2T/3$, since the three intervening intervals have length less than $l$. Assign each item to one of the two lines it meets in its core. The full sections of each assigned group have disjoint horizontal interiors on that line. We use only points strictly inside the core, so a horizontal side on a line cannot cause a tie. Hence each group has sum of $b_i$ at most $w$. The total is $2w$, so both inequalities are equalities.
\end{proof}
In particular a \textsc{no} instance of partition requires $T\ge 3(z-q)$. When $w$ is close to one this is weaker than the area lower bound. We next obtain a strict gap for this range as well.

\subsection{The cost of a short vertical projection}\label{stability}
The preceding two-line argument pays attention only to the length of a core. A short core comes from a tilted rectangle, whose horizontal sections move sideways as the height changes. This motion forces additional empty area. In the rest of the proof assume $q<z/2$. We use $q\to0$ at the fixed ratio $w$ in the reduction.

\para{Two points that almost hit all the cores}
Let $u$ be the lowest upper endpoint of any core, and let $v$ be the highest lower endpoint. If $v<u$, one point belongs to every open core, impossible by total width. If $0\le v-u<z-q$, take points just below $u$ and just above $v$, still at distance less than $z-q$. Every open core meets one of these points. Indeed no core can end before the first or start after the second, and none fits between them. The argument of Lemma~\ref{stab} gives a partition. Thus on a \textsc{no} instance
\begin{equation}\label{midspan}
                         v-u\ge z-q .
\end{equation}
Let $i$ have its core ending at $u$ and let $j$ have its core starting at $v$.

\para{Integrating unused width}
For a family of full horizontal sections present throughout an interval, the horizontal order is fixed. If their total width is $w-g$, the center of each section can move by at most $g$ throughout that interval. Its left endpoint is bounded below by the sum of widths on its left and above by that same sum plus $g$.

Take a height $y\in(u-L_i,u-q)$. Every rectangle meeting this height has a full section throughout the open interval $(y+q,u)$. Its lower cap ends by $y+q$ and its core cannot end below $u$. Its section at $y$ has length at most its full width. Apply the preceding motion observation to this family including $i$. The unused width at $y$ is at least
\[
                         \frac{|s_i|}{c_i}(u-y-q),
\]
since this is the displacement of the midpoint of $i$ over the indicated interval. Values at isolated endpoints do not enter the integral. The empty area below $u$ is therefore at least
\[
       \frac{|s_i|}{2c_i}(L_i-q)^2
            \ge\frac12 c_i\sqrt{1-c_i^2}-2q .
\]
Here $L_i-q\ge c_i-2q>0$ when $q<z/2$. Reflection gives the corresponding bound above $v$ for $j$. By \eqref{midspan} the charged regions are disjoint.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.74cm]
\fill[sea!10] (0,0) rectangle (4,2.95);
\fill[sea!10] (0,4.1) rectangle (4,6);
\draw[ink,thick] (0,0) rectangle (4,6);
\draw[ink,dashed] (0,2.95)--(4,2.95) (0,4.1)--(4,4.1);
\draw[sea,very thick] (.7,.3)--(1.38,2.95) (2.76,4.1)--(3.35,5.75);
\draw[ink,dotted] (0,1.15)--(4,1.15);
\draw[ink!60,dashed] (.918,1.15)--(.918,2.95);
\draw[rust,Stealth-Stealth] (.918,2.76)--(1.33,2.76);
\node[anchor=east] at (0,1.15){$y$};
\node[anchor=east] at (0,2.95){$u$};
\node[anchor=east] at (0,4.1){$v$};
\node[anchor=west,sea] at (1.38,2.1){$i$};
\node[anchor=east,sea] at (2.75,4.9){$j$};
\node at (2,3.52){$v-u\ge z-q$};
\begin{scope}[xshift=6.9cm,yshift=.45cm]
\draw[-Stealth,ink] (0,0)--(5.2,0) node[below]{$y$};
\draw[-Stealth,ink] (0,0)--(0,4.6) node[above]{unused width};
\filldraw[rust,fill=rust!14] (0.65,0)--(0.65,3.35)--(4.4,0)--cycle;
\node at (.65,-.35){$u-L_i$};
\node at (4.4,-.35){$u-q$};
\node[anchor=west] at (1.65,3.55){$\dfrac{|s_i|}{c_i}(u-y-q)$};
\draw[ink,-Stealth] (2.8,3.1)--(2.6,1.65);
\end{scope}
\end{tikzpicture}
\end{center}

\subsection{Combining the two lower bounds}\label{optimize}
The core lengths and the unused width restrict the same pair of directions. We can therefore keep the dependence on both vertical components until the last step. Let
\[
  f(x)=x\sqrt{1-x^2},\qquad
  \Phi_z(x,y)=\max\left\{z+x+y-2,\ \frac{f(x)+f(y)}{2w}\right\},
  \qquad z\le x,y\le1 .
\]
On a \textsc{no} instance \eqref{midspan} gives
\[
 T\ge L_i+(v-u)+L_j\ge c_i+c_j+z-3q.
\]
The two disjoint empty areas together are at most the total empty area $w(T-2)$. The preceding integration therefore gives
\[
 w(T-2)\ge \tfrac12(f(c_i)+f(c_j))-4q .
\]
Since $4/w\ge3$, the two bounds imply
\begin{equation}\label{bothlower}
          T\ge 2+\Phi_z(c_i,c_j)-4q/w .
\end{equation}

\para{An explicit bound from a chord}
For $z\le x\le1$ we have
\[
 f(x)\ge zw\,\frac{1-x}{1-z}.
\]
Indeed $f(z)=zw$, and the quotient $f(x)/(1-x)=x\sqrt{(1+x)/(1-x)}$ increases for $x<1$. At $x=1$ the inequality holds by continuity. Set $d=2-x-y$. We obtain
\[
 \Phi_z(x,y)\ge\max\left\{z-d,\frac{zd}{2(1-z)}\right\}
             \ge\frac{z^2}{2-z}.
\]
The last step follows by equating the decreasing and increasing expressions. Their common value at $d=2z(1-z)/(2-z)$ is $z^2/(2-z)$. This already gives the explicit coefficient $z/(2-z)$ on $Z$. We next give the exact minimum of the two bounds in \eqref{bothlower}.

\begin{lemma}[Minimizing over the two directions]\label{minphi}
For $0<z<1$ put $w=\sqrt{1-z^2}$ and $\tau(z)=\min_{z\le x,y\le1}\Phi_z(x,y)$. Then
\[
 \tau(z)=
 \begin{cases}
     z/2,&0<z\le2/3,\\
     2z+c_z-2,&2/3<z<1 .
 \end{cases}
\]
In the second case $c_z$ is the unique root in $(\max\{z,w\},1)$ of
\begin{equation}\label{crossingvalue}
               2z+c_z-2=\frac z2+\frac{c_z\sqrt{1-c_z^2}}{2w}.
\end{equation}
In particular $\tau(z)/z\ge\max\{1/2,z/(2-z)\}$.
\end{lemma}
\begin{proof}
\textbf{Step 1. Reduce to the boundary.}
The function $f$ is concave on $[z,1]$ since
\[
 f''(x)=\frac{x(2x^2-3)}{(1-x^2)^{3/2}}<0
           \qquad (z<x<1)
\]
and $f$ is continuous at the endpoints. Fix $x+y$. The first expression in $\Phi_z$ is constant on the resulting segment of the square. The second is concave there and has a minimum at an endpoint. By symmetry we need consider only pairs $(1,c)$ and $(z,c)$ with $z\le c\le1$.

\smallskip\noindent
\textbf{Step 2. Small $z$.}
Suppose $z\le2/3$. For $(z,c)$ the second expression is at least $z/2$. For $(1,c)$ the first expression $z+c-1$ is at least $z/2$ if $c\ge1-z/2$. In the remaining case $z\le c<1-z/2\le w$. The final inequality follows by squaring, since $z\le 4/5$. Hence
\[
          f(c)^2-z^2w^2=(c^2-z^2)(w^2-c^2)\ge0,
\]
and the second expression is at least $z/2$. At $(1,z)$ the two expressions are $2z-1$ and $z/2$. Their maximum is $z/2$.

\smallskip\noindent
\textbf{Step 3. Large $z$.}
Now $z>2/3$. For $(1,c)$ the first expression is at least $2z-1$. Its value at $c=z$ equals the maximum there since $2z-1>z/2$. For $(z,c)$ the two expressions are
\[
               2z+c-2,\qquad z/2+f(c)/(2w).
\]
Put $m=\max\{z,w\}$. For $z\le c\le m$ we have $f(c)\ge zw$ by the same factorization, so the second expression is at least $z$. For $m\le c\le1$, the first expression increases strictly and the second decreases strictly, since $m\ge1/\sqrt2$. At $m$ the second is $z>2z+m-2$. At $1$ the first is $2z-1>z/2$. Thus the minimum on this interval occurs at their unique crossing, strictly below both $z$ and $2z-1$. It is the global minimum. The explicit estimate follows from the chord bound and from $z/(2-z)>1/2$ when $z>2/3$.
\end{proof}

This minimum is exact for the two inequalities used. A matching packing need not exist. Returning to the original units, the necessary coefficient of $Z$ from this argument will be $\tau(z)/z$.

\para{Reduction and conclusion}
Take an instance of the NP-complete problem \textsc{Partition}~\cite[SP12]{gj} with $n$ positive integers $u_j$ of sum $2S$ and $u_j\le S$. The excluded cases are decidable immediately. Form $2n$ integers
\[
 2S+u_1,\ldots,2S+u_n,\quad
 \underbrace{2S,\ldots,2S}_{n\ {\rm times}}.
\]
Their half sum is $P=2nS+S$. A subset summing to $P$ has exactly $n$ elements. Indeed $n-1$ elements contribute at most $2(n-1)S+2S<P$, while $n+1$ contribute at least $2(n+1)S>P$. The excess over the $n$ base values must be exactly $S$. Conversely a solution to the original instance can be completed with base values to give a solution of size $n$.

Multiply these new integers by $w/P$ to obtain the short sides. Give every rectangle long side one. These rational data have polynomial encoding length, sum of short sides $2w$ and
\[
 q\le 3Sw/P=3w/(2n+1).
\]
Thus $q/w\to0$. A \textsc{yes} instance fits in height two by putting each part upright, side by side, in its own row. A \textsc{no} instance has height at least $2+\tau(z)-4q/w$ for all sufficiently large $n$, by \eqref{bothlower} and Lemma~\ref{minphi}.

Suppose $\lambda<\tau(z)/z$ in the guarantee of Theorem~\ref{necessary}. Choose a fixed integer $t$ with $2/t<\tau(z)-\lambda z$. On a \textsc{yes} instance the algorithm gives height at most $2+2/t+\lambda z+f(t)q$, where $f(t)$ is the additive coefficient in the theorem. Since $q\to0$ and $w$ is fixed, for sufficiently large $n$ this is strictly less than the \textsc{no}-case lower bound. One fixed rational threshold strictly between $2+2/t+\lambda z$ and $2+\tau(z)$ separates the cases once $n$ is large enough. The bounded values of $n$ can be solved by enumeration in polynomial bit time. This contradicts NP-hardness unless $\mathrm P=\mathrm{NP}$.

In the original units $Z=zD$. Therefore the coefficient of $Z$ is at least $\tau(z)/z$ and in particular at least $\max\{1/2,z/(2-z)\}$. The latter tends to one as $w$ tends to zero. This proves Theorem~\ref{necessary}. \hfill$\square$

\para{Two examples}
For $D=2W$, $z=\sqrt{3}/2$ and $w=1/2$. Substituting $0.9623$ and $0.9625$ for $c_z$ in \eqref{crossingvalue} gives opposite signs for the difference between its two sides. Thus the necessary coefficient of $Z$ exceeds $0.801$. For $D=10W$, already the chord bound gives a coefficient greater than $0.990$. These statements concern lower bounds on a proposed coefficient.

\section{Bin packing and the short-side coefficient}\label{hard}
We can encode an entire bin-packing instance into a very low strip. Tilting changes the horizontal span slightly. We choose the common thickness so that even the accumulated change is smaller than the arithmetic separation between two possible bin loads. This argument is independent of the upper bounds.

\begin{lemma}[Exact embedding of bin packing]\label{embed}
Given $n$ rational item sizes $0<a_i\le1$ for bin packing, let $Q$ be a common denominator and let $m$ be the optimum number of unit bins. In the unit strip, give the items sides $a_i$ and a common short side
\[
                        b=1/(100n^2Q^2).
\]
Then the optimum with arbitrary rotations is exactly $mb$. Every strip packing of height $Y\le nb$ gives a bin packing in at most $\lfloor Y/b\rfloor$ bins.
\end{lemma}
\begin{proof}
A bin gives a horizontal row of height $b$, so $H\le mb$. Now take any packing of height $Y\le nb$. The absolute vertical component $\sigma_i$ of the long unit vector satisfies $a_i\sigma_i\le Y$. Since $a_i\ge1/Q$, we have $\sigma_i\le nbQ$. The interval between the inner ends of the projections of the two short edges has length
\[
   a_i\sqrt{1-\sigma_i^2}-b\sigma_i
       \ge a_i-(nbQ)^2-nb^2Q\ge a_i-2n^2b^2Q^2>0 .
\]
Above each interior point of this interval the vertical section is at least $b$. Thus at most $\lfloor Y/b\rfloor$ open intervals can overlap at any point. Sort by left endpoints, releasing a color when its preceding interval ends. At every insertion a color is free among that many colors. For each color the disjoint interval lengths sum to at most one. The original sizes in the color therefore sum to at most
\[
                1+2n^3 b^2 Q^2 < 1+1/Q .
\]
They are multiples of $1/Q$, hence their sum is at most one. This proves both conclusions. The product of the input denominators is a permissible $Q$ and has polynomial bit length. If a candidate height exceeds $nb$, the trivial assignment of one item to each bin already suffices for the same extraction bound.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\fill[sea!17] (1,0.9)--(6,2.4)--(5.7,3.4)--(.7,1.9)--cycle;
\draw[ink,very thick] (1,.9)--(6,2.4)--(5.7,3.4)--(.7,1.9)--cycle;
\draw[sea,dashed] (1,.25)--(1,2.06) (5.7,.25)--(5.7,3.4);
\draw[sea,very thick,<->] (1,.35)--(5.7,.35) node[midway,below]{core};
\draw[rust,thick,<->] (3.15,1.545)--(3.15,2.635) node[midway,right]{$\ge b$};
\draw[ink,thin,<->] (5.03,3.199)--(5.33,2.199) node[midway,right]{$b$};
\begin{scope}[xshift=7.6cm,yshift=.45cm]
\draw[ink!55] (0,0)--(5.6,0);
\draw[sea,line width=3.4pt] (.05,2.2)--(2.1,2.2) (2.15,2.2)--(3.7,2.2) (3.75,2.2)--(5.55,2.2);
\draw[rust,line width=3.4pt] (.17,1.45)--(1.3,1.45) (1.42,1.45)--(4.2,1.45) (4.34,1.45)--(5.47,1.45);
\draw[ink,line width=3.4pt] (.23,.70)--(2.95,.70) (3.05,.70)--(5.31,.70);
\draw[ink!50,dashed] (2.61,-.1)--(2.61,2.65);
\node at (2.8,-.4){Three interval colors};
\end{scope}
\end{tikzpicture}
\end{center}
\noindent The tilt is exaggerated to show the two clipped ends. The right drawing illustrates coloring the open core intervals. The colors give bins after the denominator estimate in the proof.

\subsection{Consequences of the embedding}
Even the decision between two and three bins gives a useful consequence without relying on a quantitative bin-packing gap theorem.

\begin{cor}\label{partbound}
Unless $\mathrm P=\mathrm{NP}$, no polynomial-time algorithm for arbitrary rotations has an absolute ratio below $3/2$, even with $D\le W$ and all short sides identical. Any guarantee $(1+1/t)H+g(t)B$ in polynomial time for each fixed $t$ requires $g(t)\ge 1-2/t$ for every $t$.
\end{cor}
\begin{proof}
Divide the numbers of a \textsc{Partition} instance of total $2S$ by $S$, first handling numbers above $S$ directly. Two bins suffice exactly in the \textsc{yes} case. Lemma~\ref{embed} gives heights $2B$ in the \textsc{yes} case and at least $3B$ in the \textsc{no} case. Either an absolute ratio below $3/2$ or a fixed $t$ with $2+2/t+g(t)<3$ distinguishes the cases by comparison with $3B$.
\end{proof}

\subsection{Fractional packings at arbitrary angles}\label{stripLP}
The embedding also preserves a fractional benchmark. We specify the relaxation because the word \emph{configuration} has several meanings in strip packing. Here a column can contain an arbitrary subset of physical rectangles packed at arbitrary angles. It need not be a shelf or a pattern with prescribed orientations.

For each nonempty subset $S\subseteq[n]$ let $H(S)$ be its optimum strip height at the given width. Define the fractional covering value
\begin{equation}\label{geolp}
  \operatorname{LP}_{\rm strip}=\min\left\{
     \sum_{\varnothing\ne S\subseteq[n]}H(S)x_S:
     \sum_{S\ni i}x_S\ge1\quad(i\in[n]),\quad x_S\ge0
  \right\}.
\end{equation}
The value with integral multiplicities is $H$. A single column for all items suffices. In the converse direction, stack the chosen columns and delete duplicate items. The area bound gives $A/W\le\operatorname{LP}_{\rm strip}$ by multiplying each covering constraint by $a_i b_i/W$ and summing. We make no claim of efficient pricing for this LP.

For bin packing, let $\operatorname{LP}_{\rm bin}$ be the minimum sum of fractional multiplicities of subsets of total size at most one, covering each physical item with weight at least one. Indices with equal sizes remain distinct. The next assertion concerns precisely this subset formulation.

\begin{prop}[Exact fractional transfer]\label{fractionaltransfer}
On the instances of Lemma~\ref{embed}, with common short side $B=b$, we have
\[
  \operatorname{LP}_{\rm strip}=B\operatorname{LP}_{\rm bin},
  \qquad H-\operatorname{LP}_{\rm strip}
        =B\bigl(m-\operatorname{LP}_{\rm bin}\bigr).
\]
\end{prop}
\begin{proof}
Every bin becomes a row of height $B$. Applying this to each column of a fractional bin cover proves the upper bound. Conversely, fix a subset $S$. Use the \emph{same} $n,Q,B$ as in the entire instance. A horizontal stack gives $H(S)\le |S|B\le nB$. The core intervals in Lemma~\ref{embed} use at most $n$ objects, so the very same estimate $2n^3B^2Q^2<1/Q$ applies. They give a partition of $S$ into at most $\lfloor H(S)/B\rfloor$ bins. Replacing column $S$ by those bins, each with multiplicity $x_S$, preserves its contribution to every covering constraint and costs at most $x_S H(S)/B$. Summing gives the reverse inequality. The integral equality follows from Lemma~\ref{embed}.
\end{proof}

\para{The same benchmark by repeating the input}
There is also a formulation using only packings. Write $qI$ for $q$ copies of each item of instance $I$, and put $H_\infty(I)=\inf_{q\ge1}H(qI)/q$ over integers $q$. If $\operatorname{LP}_{\rm strip}=A/W$, then $H_\infty(I)=A/W$. To see this, choose a rational optimal vector in \eqref{geolp}. Even for real column costs an optimal vertex exists, since one can cap each variable at one and the feasible polytope is rational. Multiply by a common denominator $q$ and stack the resulting columns. Every item appears at least $q$ times and extra copies can be removed. This gives height at most $qA/W$, which is also the area lower bound. In particular the infimum is attained on these instances. We apply the thin-rectangle embedding only to $I$, so no assumption about its validity at larger multiplicities is required.

\subsection{The bin-packing bounds of Jansen, Ohnesorge and Pirotton}\label{bininputs}
For sufficiently large $x$ put
\[
              \Phi(x)=\sqrt{\frac{\ln x}{\ln\ln x}} .
\]
In this subsection the logarithms are natural. To specify exactly what is imported, we state the two results reported in the Hexagon preprint of Jansen, Ohnesorge and Pirotton~\cite[Theorems 1 and 2, p.~2]{jop}. In both, fix any $\delta>0$ and take $n$ explicitly listed rational sizes in
\[
             (1/3-\delta,1/3+\delta)\cap(1/4,1/2),
             \qquad \sum_i a_i=\operatorname{LP}_{\rm bin}=n/3.
\]
\begin{enumerate}
\item \emph{Integrality gap.} For every sufficiently large integer $n$ there are such instances with distinct sizes, polynomial total encoding length and $m-n/3\ge(1/2-o(1))\Phi(n)$. More precisely, for $x>\exp(1)$ solving $2\ln n=x^2(\ln x+\ln\ln x)$ the lower bound is $x/4-(1/8+o(1))x/\ln x$.
\item \emph{Approximation hardness.} For each fixed $0<\gamma<1/174$ it is NP-hard to distinguish $m=n/3$ from $m>n/3+\gamma\Phi(n)$ when $3$ divides $n$. With all sizes distinct, the same statement is given for every fixed $0<\gamma<1/2625$.
\end{enumerate}
We use the respective preprint statements as hypotheses for the applications below. The geometric embedding, the fractional transfer, the partition reductions and the algorithms are independent of them. In particular a lower bound on an LP gap alone would not prove hardness for arbitrary algorithms.

\begin{cor}[Integrality gap at exact volume]\label{gapJOP}
Assume the first result of Section~\ref{bininputs}. For every sufficiently large $n$ there are instances with a common short side $B$, pairwise distinct long sides arbitrarily close to $W/3$, and
\[
 H_\infty(I)=\operatorname{LP}_{\rm strip}=A/W=nB/3,\qquad
 H-\operatorname{LP}_{\rm strip}\ge(1/2-o(1))\,B\Phi(n).
\]
The more precise lower bound is $B[x/4-(1/8+o(1))x/\ln x]$ with the same $x$.
\end{cor}
\begin{proof}
Work at $W=1$. The sum of areas is $B\sum_i a_i=nB/3$. Substitute the bin-packing LP value and the claimed integral gap into Proposition~\ref{fractionaltransfer}. A uniform rescaling gives the assertion at any rational width. The equality for $H_\infty$ follows from the preceding stacking argument. The denominator product in Lemma~\ref{embed} has bit length at most the sum of the input bit lengths, so the construction remains polynomial in size.
\end{proof}

\begin{prop}[Transfer of additive hardness]\label{transfer}
Suppose for some fixed $\gamma>0$ it is NP-hard on a specified family of $n=3m$ rational bin items to distinguish optimum $m$ from optimum greater than $m+\gamma\Phi(n)$. On the embedded family the corresponding distinction is between height $mB$ and height above $(m+\gamma\Phi(n))B$. Unless $\mathrm P=\mathrm{NP}$, any deterministic algorithm with guarantee $(1+1/t)H+g(t)B$ and running time polynomial in $L,t$ satisfies
\[
                 \limsup_{t\to\infty}\frac{g(t)}{\Phi(t)}\ge\gamma .
\]
\end{prop}
\begin{proof}
The height distinction follows directly from Lemma~\ref{embed}. If the limit superior were smaller, choose rational $\gamma_1,\gamma_2$ strictly between its nonnegative part and $\gamma$, in that order. Call the algorithm at $t=n$. On a yes instance, for all sufficiently large $n$, its height divided by $B$ is at most
\[
  (1+1/n)m+g(n)
       \le m+1/3+\gamma_1\Phi(n)<m+\gamma_2\Phi(n).
\]
On a no instance even the optimum exceeds $m+\gamma\Phi(n)$. We can compare with the intermediate threshold to constant absolute accuracy, since both margins tend to infinity. For example, approximate $\ln n$ and $\ln\ln n$ by range reduction to $[1,2]$ followed by the series for $2\operatorname{arctanh}((x-1)/(x+1))$, whose argument has magnitude at most $1/3$ there. Using $O(\log n)$ bits with guard digits and bisection for the square root suffices. Bounded values of $n$ can be solved by enumeration. The embedding uses polynomial bit length and $t=n$ gives polynomial time. This contradicts the assumed hardness.
\end{proof}

\begin{cor}[A lower bound on the short-side coefficient]\label{noaf}
Assume the second result in Section~\ref{bininputs} and $\mathrm P\ne\mathrm{NP}$. On instances with common short side $B$, long sides arbitrarily close to $W/3$ and $\operatorname{LP}_{\rm strip}=A/W=nB/3$, the guarantee in Proposition~\ref{transfer} requires
\[
 \limsup_{t\to\infty}\frac{g(t)}{\Phi(t)}\ge\frac1{174}.
\]
Even with pairwise distinct long sides the limit superior must be at least $1/2625$. In particular neither class admits $g(t)=o(\Phi(t))$.
\end{cor}
\begin{proof}
Apply Proposition~\ref{transfer} for every fixed $\gamma$ below the respective threshold, and take the supremum. The exact-volume identity follows from Proposition~\ref{fractionaltransfer} in both cases. This yields a limit superior, without asserting a pointwise bound on $g(t)$ for every $t$.
\end{proof}

\subsection{Any fixed cap on the long sides}\label{capsection}
The same growth scale persists when the allowed lengths are much smaller than $W/3$. We give the padding argument because preserving both distinctness and the fractional optimum requires care.

\begin{cor}\label{tinycap}
Fix $0<\alpha<1$, an integer $k\ge5$ with $1/k<\alpha$, and $C_k=1+k(k-1)$. Under the respective hypotheses of Section~\ref{bininputs} the following conclusions hold under $D\le\alpha W$, even with a common short side and distinct long sides.
\begin{enumerate}
\item For infinitely many $N$ there are $N$ rectangles with
$\operatorname{LP}_{\rm strip}=A/W=NB/k$ and
\[
 H-\operatorname{LP}_{\rm strip}
 \ \ge\ \bigl(1/(2C_k)-o(1)\bigr)B\Phi(N).
\]
\item Unless $\mathrm P=\mathrm{NP}$ the limit superior of $g(t)/\Phi(t)$ in the fully polynomial guarantee is at least $1/(2625C_k)$. If repetitions of lengths are allowed the bound is $1/(174C_k)$.
\end{enumerate}
\end{cor}
\begin{proof}
Take $n=3m$ bin sizes from either family. For the gap statement use the subsequence divisible by three. For a sufficiently small fixed rational $\delta>0$ replace each original size by
\[
       a'_i=1/k+\delta\bigl(k-3+a_i-1/3\bigr)
\]
and add $M=(k-3)m$ fillers of base size $1/k-3\delta$. All $N=km$ sizes can be kept strictly between $1/(k+1)$ and $\alpha$ with a fixed positive margin. Original transformed sizes exceed $1/k$, and filler sizes are below $1/k$. Choose $\delta$ using the bounds $1/4<a_i<1/2$ alone.

\para{Distinct fillers}
Let $Q$ be a common denominator of the original sizes. We need each batch of fillers to have zero total offset, even though no two fillers should have equal size. Partition the fillers into $m$ batches of size $r=k-3\ge2$. In batch $j$ take the $r-1$ positive integers $(j-1)(r-1)+1,\ldots,j(r-1)$ and their negative sum. Multiply every integer by $\delta/(100QM^2)$. All offsets are distinct, their sum in each batch is zero, and their total absolute value is at most $\delta/(50Q)$. Here $\xi$ denotes the resulting offset of an individual filler. Choose $\delta$ with sufficient margin for these perturbations. All numbers have polynomial bit size.

\para{Full fractional and integral packings}
The transformed total size is $m$, since $\sum_i a_i=m$ and the offset sums vanish. An original triple of total size $s\le1$ with any complete batch has new size $1+\delta(s-1)\le1$. In an original fractional solution of value $m$, every positive column is a full triple and every item has coverage exactly one. Indeed every item is larger than $1/4$, at least $3m$ units of coverage are needed, and the total size equals $m$. Split each column's multiplicity equally over the $m$ choices of batch. Each filler receives coverage one. The new LP value is therefore $m$ by volume. In an integral yes instance pair the $m$ triples bijectively with the batches.

\para{Recovering original bins}
No bin takes more than $k$ new items. A bin with exactly $k$ items, including $j$ originals with index set $I$, has size
\[
         1+\delta\left(k(j-3)+\sum_{i\in I}(a_i-1/3)\right)
             +\sum_{\text{fillers in the bin}}\xi .
\]
For $j\ge4$ the expression in parentheses exceeds $k-j/12$, so this is impossible. For $j=3$, any overload in the original triple would be at least $1/Q$ and cannot be canceled by the offsets. For $j\le2$ the originals fit together automatically. Thus the original items in every bin of cardinality $k$ can go into one original bin.

In a packing in $m+u$ bins there are $ku$ vacant places and hence at most $ku$ bins with fewer than $k$ items. Keep one original bin per full-cardinality bin and send each original from a deficient bin to a separate bin. This gives at most $m+u+k(k-1)u=m+C_ku$ original bins. Hence an original excess of $\Delta$ bins implies new excess at least $\Delta/C_k$.

Apply the embedding to the padded sizes, using their new common denominator. Since $N=km$, $\Phi(3m)/\Phi(N)\to1$. This proves the claimed gap. For hardness use $t=N$ and the argument of Proposition~\ref{transfer}, replacing $1/3$ by $1/k$ and taking any constant strictly below the respective transferred threshold. The cap is fixed independently of accuracy.
\end{proof}

\para{Example of the padding}
For $k=5$ take the six sizes
\[
          (192,198,210,190,202,208)/600 .
\]
The first and last triples each sum to one. With two batches of two fillers, put $d=\delta/(100Q\cdot4^2)$. The deviations from the common filler size are $(d,-d)$ and $(2d,-2d)$. Pair each triple with each batch at weight $1/2$. Every one of the ten physical items receives weight one, in four full configurations of weight $1/2$ each. The physical items remain distinct. In an arbitrary bin with five items even a different pair of fillers cannot hide an infeasible triple, because the total offset is smaller than the minimum positive transformed overload $\delta/Q$.

\para{What the reduction establishes}
The identical short side can be extremely small, yet its binary encoding length stays polynomial. On the gap instances the difference between the optimum and the area bound is also the difference between one copy and the best average height over repetitions. The hardness statement has a different use. It prevents a fully polynomial algorithm from paying a uniformly smaller order of additive error, regardless of which relaxation the algorithm uses.

\section{Conclusions and open questions}
The three arguments use different properties of a strip. Small rotations allow a new pair of stacks. A rectangle crossing a narrow strip at an angle forces unused width. At sufficiently small common thickness the arithmetic of bin capacities survives every rotation. The last reduction preserves the full fractional covering value, even if a column may itself be an arbitrary strip packing.

The explicit coefficient $\tau(z)/z$ leaves the following questions.
\begin{enumerate}
\item Can the lower bound for a fixed ratio $D/W>1$ be improved using more than the first ending and the last starting core?
\item How many directions suffice if the list can depend on the input dimensions?
\item Can the gap of \eqref{geolp} at exact volume exceed the gap obtained here by embedding bin packing?
\end{enumerate}

\runningtitle{Strip packing with arbitrary rotations}


\begin{thebibliography}{99}
\raggedright
\small
\bibitem{ams} M. Abrahamsen, T. Miltzow and N. Seiferth. Framework for $\exists\mathbb R$-completeness of two-dimensional packing problems. \emph{TheoretiCS} 3 (2024), article 11. \href{https://doi.org/10.46298/theoretics.24.11}{doi:10.46298/theoretics.24.11}.
\bibitem{ccs} L. H. Cherri, A. C. Cherri and E. M. Soler. Mixed integer quadratically-constrained programming model to solve the irregular strip packing problem with continuous rotations. \emph{Journal of Global Optimization} 72 (2018), 89--107. \href{https://doi.org/10.1007/s10898-018-0638-x}{doi:10.1007/s10898-018-0638-x}.
\bibitem{cgjt} E. G. Coffman, Jr., M. R. Garey, D. S. Johnson and R. E. Tarjan. Performance bounds for level-oriented two-dimensional packing algorithms. \emph{SIAM Journal on Computing} 9 (1980), 808--826. \href{https://doi.org/10.1137/0209062}{doi:10.1137/0209062}.
\bibitem{gj} M. R. Garey and D. S. Johnson. \emph{Computers and Intractability. A Guide to the Theory of NP-Completeness}. W. H. Freeman, 1979. Problem SP12.
\bibitem{jop} K. Jansen, F. Ohnesorge and L. Pirotton. Additive integrality gaps and approximation hardness for bin packing with three items per bin. \emph{Hexagon}, preprint, 18 December 2026. \href{https://hexagonmath.org/2612.03895v1}{Hexagon 2612.03895v1}. \href{https://hexagonmath.org/pdf/2612.03895v1\#page=2}{Theorems 1 and 2, p.~2}.
\bibitem{jp} K. Jansen and L. Pirotton. A tight $(3/2+\eps)$-approximation for strip packing with and without rotations. \emph{Hexagon}, preprint, 18 December 2026. \href{https://hexagonmath.org/2612.03869v1}{Hexagon 2612.03869v1}. \href{https://hexagonmath.org/pdf/2612.03869v1\#page=2}{Theorems 1 and 2, p.~2}.
\bibitem{js} K. Jansen and R. Solis-Oba. Rectangle packing with one-dimensional resource augmentation. \emph{Discrete Optimization} 6 (2009), 310--323. \href{https://doi.org/10.1016/j.disopt.2009.04.001}{doi:10.1016/j.disopt.2009.04.001}.
\bibitem{jv} K. Jansen and R. van Stee. On strip packing with rotations. \emph{STOC} (2005), 755--761. \href{https://doi.org/10.1145/1060590.1060702}{doi:10.1145/1060590.1060702}.
\bibitem{kr} C. Kenyon and E. R\'emila. A near-optimal solution to a two-dimensional cutting stock problem. \emph{Mathematics of Operations Research} 25 (2000), 645--656. \href{https://doi.org/10.1287/moor.25.4.645.12118}{doi:10.1287/moor.25.4.645.12118}.
\bibitem{pao} J. Peralta, M. Andretta and J. F. Oliveira. Solving irregular strip packing problems with free rotations using separation lines. \emph{Pesquisa Operacional} 38 (2018), 195--214. \href{https://doi.org/10.1590/0101-7438.2018.038.02.0195}{doi:10.1590/0101-7438.2018.038.02.0195}.
\end{thebibliography}
\end{document}